\documentclass[11pt]{article}
\usepackage[margin=0.94in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array,graphicx,microtype}
\usepackage{mathtools}
\usepackage[T1]{fontenc}
\usepackage{tikz}
\usetikzlibrary{positioning,calc,backgrounds,fit,shapes.geometric}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\microtypesetup{expansion=false}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\comp}{\operatorname{comp}}
\newcommand{\Cl}{\mathcal{C}}
\newcommand{\lean}[1]{\texttt{\small #1}}
\newcommand{\kSH}{$k$-SH}
\newcommand{\PalomarID}{}
\hypersetup{pdfauthor={},pdfcreator={},pdfproducer={},pdftitle={The Complexity of k-Star Homoplasy}}
\pdftrailerid{}
\title{The Complexity of $k$-Star Homoplasy:\\ NP-Completeness for Every $k\ge 2$ and the Complete-Data Frontier}
\author{}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
In \emph{Startle}, Sashittal et al.\ conjectured that it is NP-hard to decide
whether a single lineage tree explains the data with at most $k$ independent
origins of each edit at each site. We prove NP-completeness for every fixed $k\ge2$ when
observations may be missing, and for every fixed $k\ge3$ with complete data.
Both reductions use binary columns with exactly $k+1$ ones, the smallest
weight at which a column can constrain the tree.

At $k=1$ a recursive algorithm works for any alphabet, even with missing data.
At $k=2$ we give two polynomial algorithms for complete binary data with at most
three ones per column. For larger supports we characterize which pairs of
splits can coexist. Lean verifies the algorithms based on recursion and local
consistency, the reductions to and from 3-SAT, and polynomial bounds on table operations.
The verified hardness argument starts with clocked nondeterministic tape
machines. We explain the passage to bit complexity separately.
\end{abstract}

\section{Introduction}
In CRISPR lineage tracing, an edit at a target site leaves a heritable mark,
or \emph{scar}. When two cells share a scar, they may have inherited it from
a common ancestor, or the same edit may have occurred independently in their
two lineages. We call each independent occurrence an \emph{origin}. The
\emph{budget} $k$ limits the number of origins of each scar at each site.

Consider three cells and two sites. A zero means unedited, a one means edited,
and a question mark means the observation is missing.
\[
\begin{array}{c|cc}
 & \text{Site 1}&\text{Site 2}\\\hline
 a&1&0\\ b&1&1\\ c&0&1
\end{array}
\qquad\longrightarrow\qquad
\begin{array}{c|cc}
 & \text{Site 1}&\text{Site 2}\\\hline
 a&1&0\\ b&1&1\\ c&?&1
\end{array}
\]
With one origin per site, the left matrix asks for a branch leading to
exactly $a,b$ and another leading to exactly $b,c$. These groups overlap,
yet neither contains the other. No tree can have both branches. On the right,
the first edit can occur above all three cells and the second above $b,c$.
A missing observation can therefore change the answer.

Sashittal, Schmidt, Chan and Raphael~\cite{startle} showed that minimizing
the total number of changes is hard for budgets of at least four. They also asked whether
\emph{existence} is hard. Can any one tree explain all the sites while
respecting the budget? Table~\ref{tab:results} summarizes our answers.

\newpage
\begin{table}[!ht]\centering\small
\caption{Existence for fixed $k$. Weight counts the ones in a binary column.}\label{tab:results}
\begin{tabular}{@{}lll@{}}
\toprule
Data and budget & Result & Where\\\midrule
Any alphabet, missing allowed, $k=1$ & Polynomial time & Theorem~\ref{thm:k1}\\
Missing allowed, $k\ge2$ & NP-complete & Theorem~\ref{thm:lift}\\
Complete, $k\ge3$ & NP-complete & Theorem~\ref{thm:complete}\\
Complete binary, $k=2$, weight $\le3$ & Polynomial time & Theorem~\ref{thm:w3}\\
Complete binary, $k=2$, any weight & Pairwise split criterion & Lemma~\ref{lem:overlap}\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Why the first difficult weight matters.}
The \emph{support} of a binary column is the set of cells observed to carry
the edit. Up to weight $k$, one origin on each carrier's terminal branch
always works. At weight $k+1$, at least two carriers must share an origin.
Both hardness proofs exploit exactly this first constraint.

With missing data we can isolate four cells at a time. Two columns sharing
one extra cell force a particular separation of the four. With complete data
we must account for every cell, but the shared origin gives us something
else to work with. We can look for disjoint pairs of cells so that every
support contains a pair. This leads both to an algorithm for triples and
to the hardness proof for larger budgets.

\paragraph{Reading guide.}
Sections~\ref{sec:model}--\ref{sec:complete} give the mathematical proofs.
Readers familiar with quartet compatibility can skip Section~\ref{sec:chain}.
Section~\ref{sec:uniform} explains how much of the complexity argument Lean
checks. Appendix~\ref{app:lock} gives a transfer for arbitrary column weights,
Appendix~\ref{app:formal} maps results to proofs, and Appendix~\ref{app:examples}
returns to the three cells above.

\section{The model and its set form}\label{sec:model}
Let $X$ be a nonempty finite set of cells and $[m]=\{1,\ldots,m\}$ the set of
sites, also called \emph{characters}. In the matrix
$A\in(\{0,1,\ldots,S\}\cup\{?\})^{X\times[m]}$, distinct positive numbers
denote distinct scars at a site. A rooted $X$-tree $T$ has leaf set $X$.
Every internal vertex except the root has at least two children. The root
may have just one, allowing a single edit shared by all leaves.
A \emph{$k$-star homoplasy phylogeny} (\kSH{}
phylogeny) is a rooted $X$-tree with labels $\ell:V(T)\to\{0,\dots,S\}^m$ such that
\begin{enumerate}
\item the root is labelled $0$,
\item for every edge $(u,v)$ and character $c$, $\ell(u)_c\neq 0$ implies $\ell(v)_c=\ell(u)_c$,
\item $\ell(x)_c=A[x,c]$ whenever $A[x,c]\neq ?$,
\item for every character $c$ and state $s\ge1$, at most $k$ edges $(u,v)$ have $\ell(u)_c=0$ and $\ell(v)_c=s$.
\end{enumerate}
The \emph{clades} of $T$ are the sets $L(v)$ of leaves below non-root vertices $v$. They form a
family $\Cl(T)$ containing all singletons. It is \emph{laminar}, meaning that any two clades are disjoint or one contains the other.
For disjoint $O,N\subseteq X$, the \emph{clade-cover number} $\comp_T(O,N)$
is the fewest clades needed to cover $O$ while avoiding $N$.
For state $s\ge1$ at site $c$, the \emph{carriers} $O_{c,s}$ and
\emph{excluded leaves} $N_{c,s}$ are
\[ O_{c,s}=\{x: A[x,c]=s\},\qquad N_{c,s}=\{x: A[x,c]\notin\{s,?\}\}. \]
A missing entry belongs to neither set. It may lie inside or outside a covering clade.

Conversely, a laminar family of nonempty sets containing every singleton gives a tree.
Attach each clade to its smallest strict superset, or to a new zero root if it is maximal.
The parent is unique by nesting.
Any chain of strict inclusions is finite and ends at the root. A singleton lies below
a clade precisely when its cell belongs to that clade. The maximal proper subclades partition each nonsingleton
clade, so it has at least two children.

\begin{lemma}[set form]\label{lem:set}
$T$ carries a \kSH{} labelling iff $\comp_T(O_{c,s},N_{c,s})\le k$ for every character $c$ and state $s\ge1$.
Moreover $\comp_T(O,N)$ equals the number of maximal $N$-free clades that meet $O$.
\end{lemma}
\begin{proof}
Here and throughout, $O$ and $N$ are disjoint. The maximal $N$-free clades are pairwise disjoint (they are laminar and none contains another).
Every $N$-free clade meeting $O$ lies inside a maximal one, so a cover needs a clade inside each
maximal $N$-free clade that meets $O$. These maximal clades form a cover, proving the
second claim.

($\Rightarrow$) Fix $(c,s)$ and let $E$ be the set of origin edges $(u,v)$ with $\ell(u)_c=0$,
$\ell(v)_c=s$. A leaf labelled $s$ has, on its path to the root, a last edge where the label of $c$
changes from $0$. By condition~2 the new label is $s$, so the leaf lies below an edge of $E$.
Conversely every leaf below an edge of $E$ is labelled $s$. So the clades $L(v)$, $(u,v)\in E$,
cover $O_{c,s}$, avoid $N_{c,s}$, and number at most $k$.

($\Leftarrow$) For each $(c,s)$ let $\mathcal M_{c,s}$ be the maximal $N_{c,s}$-free clades
meeting $O_{c,s}$, so $|\mathcal M_{c,s}|\le k$. For $s\ne s'$, a clade $C\in\mathcal M_{c,s}$
contains a leaf of $O_{c,s}\subseteq N_{c,s'}$, so it is not contained in any $C'\in\mathcal
M_{c,s'}$. The reverse containment is equally impossible. Thus $C$ and $C'$ are disjoint. Label a non-root vertex $v$ with
$\ell(v)_c=s$ if $L(v)$ lies in a clade of $\mathcal M_{c,s}$ (at most one $s$ qualifies), and $0$
otherwise. The root gets $0$. Leaf sets can only shrink on descent, so condition~2 holds. A leaf in
$O_{c,s}$ is covered, and a leaf observed as $0$ lies in every $N_{c,s}$, so condition~3 holds.
Only observed states are assigned, so positive labels stay in the given alphabet. If $(u,v)$ is an origin edge for $s$, then $L(v)\subseteq L(w)\in\mathcal M_{c,s}$. If $v\neq w$,
the parent $u$ would satisfy $L(u)\subseteq L(w)$ and carry $s$. Hence origin edges correspond to
distinct clades of $\mathcal M_{c,s}$, and condition~4 holds.
\end{proof}

\begin{lemma}[refinement and locality]\label{lem:local}
(i) If $\Cl(T)\subseteq\Cl(T')$ then $\comp_{T'}\le\comp_T$. Every rooted $X$-tree has a binary
refinement, so a \kSH{} phylogeny exists iff a binary one exists.
(ii) For nonempty $Y\supseteq O\cup N$, $\comp_T(O,N)=\comp_{T|Y}(O,N)$, where $T|Y$ is the restriction of
$T$ to $Y$ with the nonempty traces $C\cap Y$ as clades.
\end{lemma}
\begin{proof}
(i) Resolve a multifurcation by grouping two children at a time, retaining all old clades.
A cover in $T$ is a cover in $T'$. (ii) Intersecting an $N$-free cover with $Y$ gives an
$N$-free cover of $T|Y$. Conversely a clade $C\cap Y$ of $T|Y$ that avoids $N\subseteq Y$ comes
from a clade $C$ that avoids $N$.
\end{proof}

If the clade family has several
maximal members, their subtrees can be grouped at the root without losing any clade.
Restriction explains why missing data permit separate local constraints on one tree.

\begin{lemma}\label{lem:np}
Deciding the existence of a \kSH{} phylogeny is in NP.
\end{lemma}
\begin{proof}
Let $n$ and $m$ be the row and column counts. Counting edges gives at most $n-1$
branching vertices, hence at most $2n$ vertices including a possible unary root.
The non-root clades therefore give a short certificate. For an explicit verifier that
does not have to identify maximal clades, use the following alternative.

Guess $k$ subsets of the rows for each column $c$ and each anchor row $x$.
Using a row to name a state lets us ignore unobserved states even when the
alphabet bound is large. Rows with the same observed state may reuse a cover.
Represent each subset by its $n$ membership bits. Require all $mnk$ subsets to be
pairwise nested or disjoint. If $x$ shows a positive state $s$ in $c$, then for every
observed row $y$ in $c$ require
\[
 y\text{ belongs to at least one of the } k\text{ subsets for }(c,x)
 \quad\Longleftrightarrow\quad A[y,c]=s .
\]
A feasible tree supplies such subsets by Lemma~\ref{lem:set}, using empty subsets
as padding. Conversely discard empty subsets and add the singletons. For every
observed positive state, any row with that state now supplies a cover. Unobserved
states need no cover. Lemma~\ref{lem:set} finishes the proof.
\end{proof}

The certificate uses $mn^2k$ bits.
For the fixed budgets studied here the size is polynomial. If a budget is supplied
in binary one may first cap it at $n$, since singletons always supply a cover at $n$.
Section~\ref{sec:uniform} gives the formal cost model and reverse reduction.

\section{Budget one}\label{sec:k1}
\begin{theorem}\label{thm:k1}
For every $k$, a matrix admits a \kSH{} phylogeny iff its binary expansion does, where the binary
expansion has one character per pair $(c,s)$, $s\ge1$, with entry $1$ where $A[x,c]=s$, $0$ where
$A[x,c]\notin\{s,?\}$, and $?$ otherwise. For $k=1$ the expanded problem is incomplete directed
binary perfect phylogeny, so 1-SH existence is decidable in polynomial time for every alphabet and
every pattern of missing data.
\end{theorem}
\begin{proof}
The positive-state tests of the matrix coincide with the state-one tests of its expansion, so the first claim
follows from Lemma~\ref{lem:set}. Indicators of unobserved states have no ones and may be omitted, so the finite expansion
has polynomial size even when the alphabet bound is binary encoded.
At $k=1$ each nonempty support asks for a single clade containing its carriers
and avoiding all other observations in the column. This is the incomplete directed
perfect phylogeny problem~\cite{peer}. We give a direct algorithm for the original
multistate input.

A conflicting observation forces carriers of the same scar to stay together
below a proper branch. This gives a recursive test on a set $Y$ of rows.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item Accept if $|Y|\le1$.
\item Join two rows if they share an observed positive state in some column
where another row of $Y$ shows a different state, possibly zero.
\item Choose a connected component $B$. For definiteness take the one
containing the least row in a fixed order. Reject if $B=Y$.
\item Otherwise accept exactly when both $B$ and $Y\setminus B$ pass the
same test. Rebuild the graph in each part. The conflicting row may now
lie in the other part, so a previously forced link may disappear.
\end{enumerate}

To see why rejection is safe, in a feasible family take a largest proper clade
containing the least row of $Y$. It exists because singletons are present.
A link starting inside it cannot leave. The witnessing state needs one clade, and
that clade is proper because of the conflicting observation. It meets the chosen
clade and hence lies inside it by maximality. Consequently $B$ is proper.
Each recursive subproblem inherits feasibility by restriction. Conversely, join
the two families and add $Y$ as a clade. A state with no conflict on $Y$ can use
$Y$ itself. With a conflict, its carriers are linked to one another and therefore
lie wholly in one part, where a cover already exists.

On $s$ rows, $s$ rounds of adding neighbours suffice. The operation count
verified in Lean (Appendix~\ref{app:formal}) allows a scan for conflicts in every
column for each candidate link. This costs at most
$1+s+s^2(1+s(1+m(1+s)))$ visits and tests per node.
There are at most $\max(1,2n-1)$ nodes. Substituting $s=n$ gives
$O(n^5m)$ operations in total for $n,m\ge1$.

\end{proof}

The expansion relies on irreversibility. For distinct positive states of one
character, two covering clades that each contain an observed carrier of their own
state are disjoint by Lemma~\ref{lem:set}, even if they include missing entries.

\section{NP-completeness with missing data}\label{sec:missing}
\subsection{Quartets}
A \emph{quartet} $ab|cd$ is displayed by an unrooted $X$-tree when some edge separates $\{a,b\}$
from $\{c,d\}$. QUARTET COMPATIBILITY asks whether some $X$-tree displays every quartet of a given
list. It is NP-complete (Steel~\cite{steel}). Rooting an $X$-tree at an internal vertex or on a subdivided edge gives a rooted tree $T$
in which $ab|cd$ is displayed iff $\{a,b\}$ or $\{c,d\}$ is a cluster of $T|\{a,b,c,d\}$, i.e.\ a
set of the form $C\cap\{a,b,c,d\}$ with $C\in\Cl(T)$. Conversely, delete a unary stem if present and forget the root, suppressing any degree-two vertex. This gives
an $X$-tree with the same displayed quartets.

Our reduction uses one extra leaf per quartet. The key is to make two
columns compete for the placement of that leaf. We first take Steel's
hardness theorem as given and supply the route from 3-SAT in
Section~\ref{sec:chain}.

\subsection{The cross-exclusion gadget}
\begin{lemma}[cross-exclusion]\label{lem:cross}
Let $\Cl$ be laminar, and let $O_1\subseteq N_2$ and $O_2\subseteq N_1$. No leaf $w$ lies in a clade
$C$ that meets $O_1$ and avoids $N_1$ and also in a clade $D$ that meets $O_2$ and avoids $N_2$.
\end{lemma}
\begin{proof}
$C$ and $D$ share $w$, so they are nested. If $C\subseteq D$ then $D$ contains a leaf of
$O_1\subseteq N_2$. If $D\subseteq C$ then $C$ contains a leaf of $O_2\subseteq N_1$.
\end{proof}

\begin{figure}[t]\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[x=0.95cm,y=0.75cm,leaf/.style={circle,draw,inner sep=1.2pt,font=\small},
  int/.style={circle,fill=black,inner sep=1pt}]
\node at (-3.3,3.6) {\small\bfseries (a) gadget for $ab|cd$};
\node[anchor=north west,font=\small] at (-4.3,3.0) {\begin{tabular}{c|ccccc|c}
 & $a$ & $b$ & $c$ & $d$ & $w$ & other\\\hline
 $\chi^1$ & 1 & 1 & 0 & 0 & 1 & ?\\
 $\chi^2$ & 0 & 0 & 1 & 1 & 1 & ?
\end{tabular}};
\begin{scope}[xshift=3.6cm]
\node at (2,3.6) {\small\bfseries (b) completeness};
\node[leaf] (a) at (0,0) {$a$}; \node[leaf] (b) at (1,0) {$b$}; \node[leaf] (c) at (2,0) {$c$};
\node[leaf] (d) at (3,0) {$d$}; \node[leaf,fill=orange!25] (w) at (4,0) {$w$};
\node[int] (ab) at (0.5,1) {}; \node[int] (dw) at (3.5,1) {}; \node[int] (cdw) at (2.75,2) {};
\node[int] (r) at (1.6,3) {};
\draw (ab)--(a) (ab)--(b) (dw)--(d) (dw)--(w) (cdw)--(c) (cdw)--(dw) (r)--(ab) (r)--(cdw);
\begin{scope}[on background layer]
\node[draw=blue!60,fill=blue!8,rounded corners,inner sep=3pt,fit=(a)(b)] {};
\node[draw=red!60,fill=red!8,rounded corners,inner sep=3pt,fit=(d)(w)] {};
\end{scope}
\node[font=\scriptsize,align=left,anchor=west] at (4.6,1.2) {$\chi^1$: $\{a,b\}$, $\{w\}$\\$\chi^2$: $\{d,w\}$, $\{c\}$};
\end{scope}
\begin{scope}[xshift=13.4cm]
\node at (0.3,3.6) {\small\bfseries (c) soundness};
\draw[rounded corners,blue!60,fill=blue!6] (-1.4,0.1) rectangle (1.0,2.4);
\draw[rounded corners,red!60,fill=red!6] (-0.4,0.4) rectangle (2.0,2.8);
\node[font=\scriptsize] at (-0.95,1.9) {$C\ni a$};
\node[font=\scriptsize] at (1.55,2.45) {$D\ni c$};
\node[leaf,fill=orange!25] at (0.3,1.1) {$w$};
\node[font=\scriptsize,align=center] at (0.3,-0.55) {$C\cap D\neq\emptyset$ but neither\\contains the other};
\end{scope}
\end{tikzpicture}}
\caption{The quartet gadget. (a) Two characters on the quartet leaves and a fresh leaf $w$, all
other entries missing. (b) If $\{a,b\}$ is a cluster, hanging $w$ next to $d$ covers both
characters with two clades. (c) If neither side is a cluster on the quartet, $w$ must share a $\{c,d\}$-free clade with $a$ or $b$ and
an $\{a,b\}$-free clade with $c$ or $d$. Two clades through $w$ are nested, which is impossible.}
\label{fig:quartet}
\end{figure}

\begin{theorem}[$k=2$]\label{thm:k2}
QUARTET COMPATIBILITY reduces in polynomial time to 2-SH existence with missing data. Each
quartet $ab|cd$ becomes a fresh leaf $w$ and the two binary characters
\[\chi^1:\ 1 \text{ on } \{a,b,w\},\ 0 \text{ on } \{c,d\};\qquad
  \chi^2:\ 1 \text{ on } \{c,d,w\},\ 0 \text{ on } \{a,b\}.\]
All other entries are missing.
\end{theorem}
\begin{proof}
\emph{Soundness.} Let $T$ be a 2-SH phylogeny for the image and fix a quartet $ab|cd$. Suppose
neither $\{a,b\}$ nor $\{c,d\}$ is a cluster of $T|\{a,b,c,d\}$. No clade avoiding $c,d$ contains both $a,b$. Thus in a cover of $\{a,b,w\}$ by two $\{c,d\}$-free clades, $a$
and $b$ lie in different clades and $w$ lies in one of them. Hence $w$ lies in a clade $C$ that
meets $\{a,b\}$ and avoids $\{c,d\}$. Symmetrically $w$ lies in a clade $D$ that meets $\{c,d\}$ and
avoids $\{a,b\}$. Lemma~\ref{lem:cross} with $O_1=N_2=\{a,b\}$ and $O_2=N_1=\{c,d\}$ excludes this
(Figure~\ref{fig:quartet}c). So $T$ displays every quartet, and its restriction to the taxa,
unrooted, is an $X$-tree displaying the list.

\emph{Completeness.} Root a tree displaying every quartet and refine it to a binary tree $T$. For a
quartet $ab|cd$ with $\{a,b\}$ a cluster of $T|\{a,b,c,d\}$ (the other case is symmetric), insert
$w$ as the sister of $d$. The clade $A_0$ with $A_0\cap\{a,b,c,d\}=\{a,b\}$ does not contain $d$,
so it is unchanged and $\{A_0,\{w\}\}$ covers $\chi^1$, while $\{\{d,w\},\{c\}\}$ covers $\chi^2$.
Both covers use clades of the enlarged tree, even when $A_0$ also contains other taxa.
Each fresh leaf appears only in its own two characters, so by Lemma~\ref{lem:local}(ii) the
insertions do not interfere. The image has $|X|+|Q|$ leaves and $2|Q|$ characters.
\end{proof}

\subsection{One common pool for all columns}
Why not simply add $k-2$ new ones to every column? A new carrier can
share a clade with an old one and cost no extra origin. Instead, take a pool
of leaves and require \emph{every} choice of the new carriers to work on the
same tree. The tree can absorb some choices for free, but it cannot absorb them all.

\begin{lemma}[shared pool]\label{lem:pool}
Consider binary columns $(O,N)$ at budget $j$. Choose a common pool $U$ of new leaves and
an integer $t\ge0$. If $t>0$, assume $|U|\ge |O|+2t-1$ for each column. Replace that column by
\[
       (O\cup S,\ N\cup(U\setminus S))\qquad(S\subseteq U,\ |S|=t).
\]
The old instance is feasible at $j$ exactly when the new one is feasible at $j+t$.
\end{lemma}
\paragraph{The first step up.} To raise the budget from two to three, use
four new leaves. Replace a column with carriers $a,b,w$ by four columns,
each adding a different pool leaf as a carrier and marking the other three
zero. A clade containing just one pool leaf can absorb it for free only
if it also contains an old carrier. Such clades for different pool leaves
are disjoint. With just three old carriers, at least one of the four columns
must spend a whole origin on its new leaf.
\begin{proof}
Extend a solution by attaching the leaves of $U$ separately at the root. Use singleton
clades for the $t$ new ones in each column.

Conversely fix a solution of the new instance and one old column. Descend from $r=t$ to
$r=0$, maintaining for every $r$-subset $S\subseteq U$ the bound
\[
  \comp_T(O\cup S,N\cup(U\setminus S))\le j+r.
\]
For the step to $r<t$, fix $S$ of size $r$ and put $A=O\cup S$, $V=U\setminus S$.
Then $|V|>|A|$. Call $u\in V$ linked if a clade through $u$ misses $V\setminus\{u\}$
and meets $A$. Witness clades for distinct linked leaves are disjoint. Neither contains
the other, since each excludes the other leaf. Each witness meets $A$,
so at most $|A|$ leaves are linked. Choose an unlinked $u$.
In the cover for $S\cup\{u\}$ every clade avoids $V\setminus\{u\}$.
Thus no clade through $u$ can meet $A$, since it would witness a link.
Discard all clades through $u$. At least one disappears, and the remaining
clades cover $A$ while avoiding $V$ and $N$.
This proves the step. At $r=0$ restrict to the original leaves.
\end{proof}

\begin{theorem}[every fixed $k\ge2$]\label{thm:lift}
Binary \kSH{} existence with missing observations is NP-complete even when each character
has exactly $k+1$ ones. At $k=2$ two zeros suffice. At $k>2$ we use exactly $k+2$ zeros.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:pool} to Theorem~\ref{thm:k2} with $j=2$, $t=k-2$ and
$u=|U|$ equal to zero at $k=2$ and $2k-2$ otherwise. The matrix has
$|X|+|Q|+u$ rows and $2|Q|\binom{u}{k-2}$ columns, each with $3+t$ ones and
$2+u-t$ zeros. For fixed $k$ this takes polynomial time to write.
Hardness follows from quartet compatibility and membership from Lemma~\ref{lem:np}.
\end{proof}

The pool is especially economical for small supports. For arbitrary weights,
Appendix~\ref{app:lock} gives a different transfer that adds only a constant
number of columns at fixed $k$.

\subsection{A self-contained route from 3-SAT}\label{sec:chain}
Readers who use Steel's theorem directly can continue with Section~\ref{sec:complete}.
Here we spell out the two steps connecting 3-SAT to the quartet input of
Theorem~\ref{thm:k2}. Let a formula have $v$ variables and
$q$ clauses with three literal positions each. Repetitions are allowed. A literal is
a variable and a requested truth value. The standard hardness of this form follows
from satisfiability in conjunctive normal form~\cite{karp}. Repeat a literal in a nonempty short clause.
Split a long clause $A\lor B$ into $A\lor y$ and $\neg y\lor B$, with two literals
in $A$ and a fresh $y$. A satisfying assignment extends by setting $y$ true if $A$
is false and false otherwise. Together the new clauses imply the old one.
Iterate, replacing any empty clause by a fixed contradiction.

\paragraph{First step, strict betweenness.}
Write $[a,b,c]$ when the rank of $b$ lies strictly between the ranks of $a$ and $c$.
Unrelated points may tie. Choose a common point $o$ and give each variable two
points for its two signs. Require $[x^+,o,x^-]$. Include one new variable $z$ for
each clause and one global variable $f$. Read the side of $f^+$ as false.
Opposite signs then have opposite truth values.

For a clause $a\lor b\lor c$ impose the following two tests on signs, using new
points for the three positions of each test,
\[
       (a,\neg b,z),\qquad (\neg z,\neg c,f).
\]
For a requested sign $s$, its private copy $u$ must satisfy $[u,o,\neg s]$.
Thus it lies on the side of $s$. Require the three copies of each test to be in
strict betweenness order. This is possible precisely when equal endpoint signs
force the middle sign to agree. Indeed, take $o$ at rank $3$ and the original signs
at ranks $0$ and $6$. For opposite endpoints use $0$ and $6$ in the requested order,
with the middle at $1$ or $5$. For equal endpoints use $0,1,2$ or $6,5,4$.
Copies of different tests are independent.

If $a,b,z$ were all equal, the endpoints of $(a,\neg b,z)$ would agree
and the middle sign would disagree. Conversely, this is the only forbidden
pattern up to exchanging the sides. Thus the two tests respectively exclude
all three entries agreeing in $(a,b,z)$ and in $(\neg z,c,f)$.
If $a$ and $b$ are both false, the first forces $z$ true and the second forces $c$
true. Conversely set $z=\neg(a\lor b)$ for a satisfied clause. Both tests pass.
The construction has $2v+8q+3$ points and $b_0=v+9q+1$ betweenness constraints,
all with distinct points even when a clause repeats literals.
\paragraph{Second step, six quartets per constraint.}
Use Steel's construction~\cite{steel}. Introduce two common leaves $\ell,r$ and,
for $[a,m,z]$, four private leaves $p,p',s',s$. Require
\[
 \begin{array}{lll}
 P:\ pp'|am & D:\ pa|mz & {E}:\ pm|zs\\
 Q:\ pz|ss' & L:\ \ell p|p'r & R:\ \ell s|s'r
 \end{array}
\]
Given ranks, put $\ell,r$ first and last. Place the private pairs in the gaps
before and after the original points. For $a<m<z$ in rank order, the local order is
$\ell,p,p',a,m,z,s,s',r$. For $z<m<a$ use
$\ell,s,s',z,m,a,p,p',r$. The private pairs can reuse ranks in the same gap.
The nested prefix sets of these ranks display all six quartets.

For the converse, orient each edge cut either way. Two such sides cannot have all
four regions of their Venn diagram nonempty, by laminarity of the underlying clades.
Choose sides $P,D,E,Q,L,R$ containing the left pair and excluding the right pair
of the six quartets, respectively. Then $D\subseteq E$, since $p$ lies in both,
$m$ only in $E$, and $z$ in neither. These witnesses occupy three regions,
so the fourth, $D\setminus E$, must be empty. Likewise $p'\in D$ by comparing $P,D$ on
$p,a,m$, and $s'\notin E$ by comparing $Q,E$ on $p,z,s$.
The side $D$ contains at least one of $\ell,r$, since $L$ separates $p,p'$ and
also separates $\ell,r$. Similarly $E$ cannot contain both $\ell,r$, since $R$
separates $s,s'$ outside $E$. Thus $D,E$ separate the common leaves in the
same direction. All cut sides containing $\ell$ and excluding $r$ form a chain.
Rank a point by the number of these sides containing it. The cuts $D,E$, or
their complements, give strict successive inequalities on $a,m,z$ in one of the
two orders. This single rank function works for every constraint.

\paragraph{Size of the composition.}
The $b_0$ constraints give $6b_0$ quartets. With $t=k-2$ and pool size
$u$ as in Theorem~\ref{thm:lift}, the resulting matrix has
\[
   (2v+8q+3)+2+4b_0+6b_0+u\quad\text{rows and}\quad
   12b_0\binom{u}{t}\quad\text{columns}.
\]

\section{Complete data}\label{sec:complete}
Without missing entries $N_{c,s}$ is the complement of $O_{c,s}$, every character constrains the
whole tree, and the local gadgets of Section~\ref{sec:missing} are unavailable. After removing contained clades, the remaining clades of a
cover are disjoint and \emph{pure} (contained in $O$), so Lemma~\ref{lem:set} reads as follows.

\begin{lemma}\label{lem:csp}
A complete matrix admits a \kSH{} phylogeny iff each set $O_{c,s}$ can be partitioned into at most
$k$ blocks such that all blocks of all characters form a laminar family. In a binary tree a
binary character with exactly $k+1$ ones has a cover of size at most $k$ iff
its support contains a \emph{cherry}, a two-leaf clade below the root.
Two leaves that are themselves children of the root do not form a cherry.
\end{lemma}
\begin{proof}
The first statement is Lemma~\ref{lem:set}, using that a laminar family together with all
singletons is the clade family of a tree. For the second, a cover of $k+1$ ones by $k$ pure clades
has a clade containing at least two ones, hence a cherry. Conversely a cherry and $k-1$ singletons
suffice.
\end{proof}

\begin{corollary}[Hitting every support]\label{cor:hit}
A complete binary matrix with exactly $k+1$ ones per column admits a
\kSH{} phylogeny if and only if there is a \emph{matching}, a collection
of pairwise disjoint pairs of leaves, that \emph{hits} every support.
A pair hits a support when both of its leaves belong to the support.
\end{corollary}
\begin{proof}
Refine a feasible tree to binary clades and take all cherries. Conversely, include the matched pairs
and every singleton in a laminar family. Extra cherries in a refinement do no harm.
\end{proof}

\subsection{Complete data at budget three and above}
We first encode a Boolean formula by asking for a matching hitting triples and quadruples (Figure~\ref{fig:sat}).
Then we give every support the same weight using a common pool of extra vertices.

\begin{figure}[t]\centering
\begin{tikzpicture}[x=1.0cm,y=1.0cm,v/.style={circle,draw,inner sep=1.4pt,font=\small,fill=white}]
\foreach \shift/\title/\mA/\mB/\free in {0/True ($x=1$)/{u/n1}/{v/n2}/p,7.2/False ($x=0$)/{u/p1}/{v/p2}/n}{
\begin{scope}[xshift=\shift cm]
\node[font=\small\bfseries] at (0,2.1) {\title};
\coordinate (P1) at (-2,1); \coordinate (N1) at (-2,-1); \coordinate (P2) at (2,1);
\coordinate (N2) at (2,-1); \coordinate (U) at (-0.7,0); \coordinate (V) at (0.7,0);
\fill[blue!12,draw=blue!50] (P1)--(N1)--(U)--cycle;
\fill[blue!12,draw=blue!50] (P2)--(N2)--(V)--cycle;
\draw[red!75!black,thick,fill=red!10,fill opacity=.45] (P1)--(U)--(N2)--(V)--cycle;
\draw[red!75!black,thick,dashed] (P2)--(V)--(N1)--(U)--cycle;
\foreach \x/\name in {-2.48/T_1,2.48/T_2}
  \node[blue!65!black,font=\small] at (\x,0) {$\name$};
\node[red!75!black,font=\small] at (-1.14,1.13) {$Q_1$};
\node[red!75!black,font=\small] at (1.14,1.13) {$Q_2$};
\node[v] (p1) at (P1) {$p_1$}; \node[v] (n1) at (N1) {$n_1$}; \node[v] (p2) at (P2) {$p_2$};
\node[v] (n2) at (N2) {$n_2$}; \node[v] (u) at (U) {$g_1$}; \node[v] (v) at (V) {$g_2$};
\foreach \e in \mA {\foreach \a/\b in \e {\draw[line width=2.2pt,black!80] (\a)--(\b);}}
\foreach \e in \mB {\foreach \a/\b in \e {\draw[line width=2.2pt,black!80] (\a)--(\b);}}
\end{scope}}
\node[font=\scriptsize,align=center] at (0,-1.6) {$p_1,p_2$ free for clauses with $x$};
\node[font=\scriptsize,align=center] at (7.2,-1.6) {$n_1,n_2$ free for clauses with $\neg x$};
\begin{scope}[xshift=3.6cm,yshift=-2.9cm]
\node[v] (l1) at (-1.2,0) {$\ell_1$}; \node[v] (l2) at (0,0.6) {$\ell_2$}; \node[v] (l3) at (1.2,0) {$\ell_3$};
\node[v,fill=orange!25] (h) at (0,-0.6) {$h$};
\begin{scope}[on background layer]\fill[green!10,draw=green!50!black] (-1.45,0) -- (0,0.95) -- (1.45,0) -- (0,-0.95) -- cycle;\end{scope}
\draw[line width=2.2pt,black!80] (h)--(l1);
\node[font=\scriptsize,anchor=west] at (1.8,0) {For $\ell_1\lor\ell_2\lor\ell_3$, pair $h$ with a free port.};
\end{scope}
\end{tikzpicture}
\caption{The four sets for each variable are the blue triangles $T_1,T_2$
and the solid and dashed red quadrilaterals $Q_1,Q_2$, respectively.
Each must contain a matched pair, as must the green clause below. The thick edges in
each variable gadget leave both ports of the true sign available for clauses.}\label{fig:sat}
\end{figure}

\begin{lemma}[variable gadget]\label{lem:var}
Consider vertices $p_1,p_2,n_1,n_2,g_1,g_2$ and the sets
$T_1=\{p_1,n_1,g_1\}$, $T_2=\{p_2,n_2,g_2\}$, $Q_1=\{p_1,n_2,g_1,g_2\}$, $Q_2=\{p_2,n_1,g_1,g_2\}$. A set
$W\subseteq\{p_1,p_2,n_1,n_2\}$ of \emph{available} ports admits disjoint pairs inside
$W\cup\{g_1,g_2\}$ hitting all four sets iff $\{n_1,n_2\}\subseteq W$ or $\{p_1,p_2\}\subseteq W$.
\end{lemma}
\begin{proof}
If $n_1,n_2\in W$ use $g_1n_1,g_2n_2$. If $p_1,p_2\in W$ use $g_1p_1,g_2p_2$. Conversely, if neither sign is wholly available, some $p_i$ and $n_j$ are missing.
For $i=j$ the corresponding triangle has only one available vertex.
For $i\ne j$ each triangle must still have two available vertices to be hit,
forcing its helper to pair with its remaining port.
The quadruple containing $p_i,n_j$ and the two helpers is then unhit.
\end{proof}

\begin{theorem}[complete data, $k\ge3$]\label{thm:complete}
For every fixed $k\ge3$, \kSH{} existence for complete binary matrices is NP-complete, already when
every character has weight exactly $k+1$.
\end{theorem}
\begin{proof}
The gadget supplies just two ports of each sign. A variable in a 3-SAT
formula can appear arbitrarily often, even several times in one clause.
We give each occurrence its own copy and use a cycle of implications
to make all copies agree.

For a formula with $v$ variables and $q$ clauses, make $3q+2$ copies of
each variable. Number clauses and positions from zero. At position $i$ of clause $c$,
replace the variable by its copy numbered $3c+i$ and keep the sign. On the copies of
each variable impose $x_j\Rightarrow x_{j+1}$, written as the two-literal
clause $\neg x_j\lor x_{j+1}$, including
the last-to-first implication. These force equality, and the two spare copies ensure
that even a cycle for an unused variable has distinct adjacent vertices.
Every clause now contains two or three distinct copies. For each copy and each sign
reserve one port for an original occurrence and another for the implication cycle.

Each resulting copy $x$ receives the gadget of
Lemma~\ref{lem:var}. Its two positive ports serve the positive occurrences and its two negative
ports the negative ones. Each clause receives a private vertex $h$ and the set consisting of its
literal ports and $h$ (a quadruple, or a triple for a two-literal clause).

\emph{Completeness.} Pair $g_1 n_1, g_2 n_2$ for true variables and $g_1 p_1, g_2 p_2$ for false ones. In
each clause pair $h$ with the port of a true literal, which its gadget leaves free. Each port serves
at most one occurrence, so the pairs are disjoint.

\emph{Soundness.} Call $x$ true iff some positive port of $x$ is paired outside its gadget. The pairs
inside the gadget hit its four sets using only ports not paired outside, so by Lemma~\ref{lem:var}
a true variable keeps both negative ports, which are therefore not used by any clause. A clause set
is hit by a pair containing one of its ports, paired outside its gadget (with $h$ or with the port
of another variable). A positive port used this way makes its variable true. A negative port used
this way prevents the gadget from keeping both negative ports, so it keeps both positive ports, no
positive port is used, and the variable is false. Either way the clause is satisfied.

\emph{Matrix layer.} For each support $B$ of size $b\in\{3,4\}$ take all
$B\cup S$ with $S\subseteq U$ and $|S|=k+1-b$, using one common pool $U$ of $2k-2$ new leaves.
All other leaves have entry zero. In the forward direction the old matching already hits
each enlarged support. In reverse, extract a matching on the enlarged instance.
If it misses $B$, extend $B$ one vertex at a time without creating a matched pair.
At current size $r\le k$ at least $2k-2-(r-b)>r$ pool vertices remain, and at most $r$
have partners in the current set. This constructs an unhit support of size $k+1$,
a contradiction. Restrict the matching to old vertices. Equivalently the descent of
Lemma~\ref{lem:pool} applies separately to each $B$ at $j=b-1$.
There are six vertices and four sets per copy, with one further vertex and one
set per clause of the transformed formula. Put $d=v(3q+2)$ and $u=2k-2$.
The implication clauses give $d$ more triples and the original clauses give $q$
more quadruples. Before removing duplicate columns the matrix has
\[
  7d+q+u\quad\text{rows and}\quad
  3d\binom{u}{k-2}+(2d+q)\binom{u}{k-3}\quad\text{columns}.
\]
These dimensions are polynomial for fixed $k$. Apply Lemma~\ref{lem:np}.
\end{proof}

\paragraph{One input bit per entry.}
The reduction is a uniform projection in the following encoding.
Represent the literal table $F$ by bits $[F(c,i)=(x,s)]$ for variables $x$
and signs $s$. All entries for the variable sets and implication clauses are constants.
The same holds for every pool row and every helper or clause vertex. In an original
clause column, a port row can depend on the input only if it is the original-occurrence
port of copy $3c+i$ for some position $i$. In that case the entry is exactly the
indicator above. Thus each output entry is constant or copies a single positive
indicator. Its address depends only on row and column indices.

\paragraph{Why this many leaves?} The pool size $2k-2$ is sharp for this inference about a fixed matching
for triples when $k\ge3$. With only $2k-3$ pool leaves, match each vertex of the triple to a different
pool leaf and pair the remaining $2k-6$ among themselves. An extension avoiding these
edges could take at most one leaf from each of $k-3$ pairs, yet needs $k-2$ leaves.
Every extension is hit although the triple is missed. This does not rule out smaller
reductions by other methods.

\subsection{Budget two and supports of size at most three}
\begin{theorem}\label{thm:w3}
Complete binary 2-SH with at most three ones per column is decidable in polynomial time.
\end{theorem}
\begin{proof}
Ignore duplicate supports and supports of size at most two. The latter are covered
by singletons on every tree. Let $\mathcal T$ be the remaining family of triples.
We need a matching hitting every member of $\mathcal T$.

\emph{The score argument.}
Give each pair $e$ weight $w(e)=|\{T\in\mathcal T:e\subseteq T\}|$.
Two disjoint pairs cannot both lie in a triple, so every matching $M$ satisfies
\[
\sum_{e\in M}w(e)=|\{T\in\mathcal T\mid \exists e\in M,\ e\subseteq T\}|.
\]
A maximum-weight matching~\cite{edmonds} reaches $|\mathcal T|$ exactly when
the instance is feasible. At weight four, two edges may score on one support
and this equality can fail.

\emph{A direct algorithm.}
The matching argument already proves the theorem. A second proof gives
an elementary algorithm we can verify in Lean without implementing
Edmonds' algorithm. It also explains why checking local choices works
for triples and where that reasoning fails for larger supports.

Regard each triple $T$ as a variable. Its value $x\in T$ is the vertex
we omit, leaving the pair $T\setminus\{x\}$. A record
$((T_1,x_1),(T_2,x_2))$ is allowed if the two remaining pairs are equal
or disjoint. Thus a consistent assignment gives a hitting matching, and
a hitting matching tells us which vertex to omit from each triple.

The crucial property is that we can combine three allowed records into
another one by voting separately on the two omitted vertices. Let
$\mu(a,b,c)$ return $b$ if $b=c$ and $a$ otherwise. This picks the
majority whenever two votes agree and the first vote in a three-way tie.

Write three allowed records on the same triples as $(a_1,a_2)$,
$(b_1,b_2)$ and $(c_1,c_2)$. If the last two agree in both coordinates,
voting returns the second record. If they differ in both, it returns the
first. Suppose $b_1=c_1$ but $b_2\ne c_2$. Why is the new combination
$(b_1,a_2)$ allowed? The pair selected by $b_1$ is compatible with two
distinct pairs in $T_2$. Those pairs intersect, so it cannot equal either
without conflicting with the other. It must avoid both, hence all of
$T_2$. It can therefore accompany \emph{any} choice on $T_2$. The other
case follows by symmetry.

\emph{Pruning the table.}
Store all allowed records, including comparisons of a variable with itself.
In each simultaneous sweep keep a record only if it extends to every
third variable. For each such variable we need a value passing its own
diagonal test and linked to both endpoints in the previous table. Check
both directions to preserve symmetry. Include the endpoints themselves
among the test variables.
Stop after as many sweeps as there were initial records. Every changing sweep
removes a record, so the final table is stable. Accept if each variable still
has a diagonal record. A solution survives every sweep. Closure under voting
also survives, since three witnesses for a test variable can be combined by
voting, preserving each of the five required records.

To prove sufficiency, extend any assignment satisfying all pair tests on its
assigned variables by one new variable $T^*$. Call a value at $T^*$ good if its
diagonal record survives. There is a good value by acceptance. For one or two assigned variables a
common good value linked to them exists by stability, using the diagonal for
a single variable. For a larger set pick three distinct assigned variables.
By induction take three good values, each linked to all the assigned variables
except possibly a different one of these three. Vote on the values.
The result remains good because the vote returns one of its arguments.
For any assigned variable, two of the three witnesses link to its prescribed
value. The third witness passes its own diagonal test, so stability gives a link
from it to \emph{some} value of that variable. Vote on the three links in each
direction. The two prescribed values win, giving the required link. This completes
the extension and hence the assignment.
\end{proof}

For $n$ vertices and $m$ input supports, put $r=(mn)^2$. The operation
count verified in Lean (Appendix~\ref{app:formal}) is $O(m^5n^5)$ for
$m,n\ge1$. The explicit upper bound, valid also for empty inputs, is
\[
  m+r+r^2\bigl(1+m(1+5n)\bigr)+m(1+n).
\]
There are at most $r$ records. The count charges support visits, compatibility
tests, record and variable visits, and membership probes. A direct implementation
can store the table as a Boolean array. Even scanning the table per probe incurs
only polynomial overhead.

\subsection{Why the same local test fails at higher budgets}
At weight $k+1$ one can use a pair as the value of a support, with two
values compatible when equal or disjoint. A pair represents the partition
into that pair and $k-1$ singletons. The matching characterization makes
this formulation exact. The following example explains the role of the
weight bound in the preceding algorithm.

\begin{proposition}\label{prop:limit}
Let $k\ge3$. On $2k+1$ leaves take every $(k+1)$-set as a complete support.
There is no feasible tree at budget $k$. Yet every compatible choice on at
most $k-1$ supports extends to any one further support.
\end{proposition}
\begin{proof}
A matching has at most $k$ pairs. Remove one endpoint of each. At least
$k+1$ leaves remain and no selected pair lies among them. A support on
these leaves is missed.

Now fix at most $k-1$ compatible choices and let $S$ be the next support.
If $S$ contains a chosen pair, reuse it. Otherwise each chosen pair occupies
at most one leaf of $S$. At least two leaves of $S$ are free, and we may
select them together.
\end{proof}
In particular each compatible pair of values has a witness at every third
support. The path-consistency test cannot delete any of these pairs of
values. The same witnesses survive if further partitions are allowed.
For $k=3$ the example uses the $35$ four-element subsets of seven leaves.

The extension bound is sharp. Select $k$ disjoint pairs. The unpaired leaf
together with one endpoint per pair forms a support containing no selected
pair and only one free leaf.

\subsection{Two origins and arbitrary weights}\label{sec:open}
For three carriers a single omitted vertex specifies a split. A larger
support can have exponentially many two-block splits. Even so, the
ways in which two overlapping supports can split together fall into
just three patterns. Figure~\ref{fig:overlap} groups the leaves within
each region to show these patterns.

\begin{figure}[t]\centering
\begin{tikzpicture}[x=1cm,y=0.55cm]
\foreach \row/\lab in {0/(i),-3.2/(ii),-6.4/(iii)}{
 \node[font=\small\bfseries] at (-0.9,\row+0.1) {\lab};
 \draw[gray] (0,\row-0.35) rectangle (3,\row+0.35); \node[font=\scriptsize] at (1.5,\row) {$L$};
 \draw[gray] (3,\row-0.35) rectangle (6,\row+0.35); \node[font=\scriptsize] at (4.5,\row) {$I$};
 \draw[gray] (6,\row-0.35) rectangle (9,\row+0.35); \node[font=\scriptsize] at (7.5,\row) {$R$};
}
\fill[blue!25] (0,0.6) rectangle (2.95,1.1); \fill[blue!45] (3.05,0.6) rectangle (6,1.1);
\fill[red!25] (3,-1.1) rectangle (7.45,-0.6); \fill[red!45] (7.55,-1.1) rectangle (9,-0.6);
\node[font=\scriptsize,anchor=west] at (9.2,0.85) {$\mathcal P_1=\{L,\ I\}$};
\node[font=\scriptsize,anchor=west] at (9.2,-0.85) {$\mathcal P_2=\{I\cup R_1,\ R_2\}$};
\fill[blue!25] (0,-2.6) rectangle (1.45,-2.1); \fill[blue!45] (1.55,-2.6) rectangle (6,-2.1);
\fill[red!25] (3,-4.3) rectangle (5.95,-3.8); \fill[red!45] (6.05,-4.3) rectangle (9,-3.8);
\node[font=\scriptsize,anchor=west] at (9.2,-2.35) {$\mathcal P_1=\{L_2,\ L_1\cup I\}$};
\node[font=\scriptsize,anchor=west] at (9.2,-4.05) {$\mathcal P_2=\{I,\ R\}$};
\fill[blue!25] (0,-5.8) rectangle (4.45,-5.3); \fill[blue!45] (4.55,-5.8) rectangle (6,-5.3);
\fill[red!25] (3,-7.5) rectangle (4.45,-7.0); \fill[red!45] (4.55,-7.5) rectangle (9,-7.0);
\draw[dashed] (4.5,-7.7) -- (4.5,-5.1); \node[font=\scriptsize] at (4.5,-7.95) {cut of $I$};
\node[font=\scriptsize,anchor=west] at (9.2,-5.55) {$\mathcal P_1=\{L\cup I_1,\ I_2\}$};
\node[font=\scriptsize,anchor=west] at (9.2,-7.25) {$\mathcal P_2=\{I_1,\ I_2\cup R\}$};
\end{tikzpicture}
\caption{The three shapes of a compatible pair of two-block splits of overlapping characters
(Lemma~\ref{lem:overlap}). Blue blocks split $O_1=L\cup I$, red blocks split $O_2=I\cup R$. In the
coupled bridge (iii) one cut of $I$ fixes both splits.}\label{fig:overlap}
\end{figure}

\begin{lemma}[compatibility across an overlap]\label{lem:overlap}
Let $O_1,O_2$ overlap, with $L=O_1\setminus O_2$, $I=O_1\cap O_2$ and $R=O_2\setminus O_1$ all
nonempty. Split each support $O_i$ into two nonempty blocks, denoted
$\mathcal P_i=\{A_i,B_i\}$. The four blocks are pairwise nested or disjoint
iff at least one of the following holds. Subscripts denote disjoint decompositions
of the indicated regions.
\begin{align*}
\text{(i)}\quad &\mathcal P_1=\{L,I\}, &
\mathcal P_2&=\{I\cup R_1,R_2\}, && R_2\ne\emptyset,\\
\text{(ii)}\quad &\mathcal P_1=\{L_2,L_1\cup I\}, &
\mathcal P_2&=\{I,R\}, && L_2\ne\emptyset,\\
\text{(iii)}\quad &\mathcal P_1=\{L\cup I_1,I_2\}, &
\mathcal P_2&=\{I_1,I_2\cup R\}, && I_1,I_2\ne\emptyset .
\end{align*}
The first two forms overlap exactly when both splits isolate $I$.
\end{lemma}
\begin{proof}
Call a block of $O_1$ mixed if it meets both $L$ and $I$. A mixed block $U$ cannot lie inside a block
of $O_2$, which avoids $L$, so every block of $O_2$ meeting $U$ lies inside $U\cap I$. The symmetric statement holds for $O_2$. If no block of $O_1$ is mixed, its blocks are $L$ and $I$, and one block of $O_2$ meets $R$. This block either contains $I$ or misses $I$ entirely, forcing
(i). If no block of $O_2$ is mixed we obtain (ii). Otherwise let $U$ and $V$ be mixed blocks of $O_1$
and $O_2$, with complements $U'$ and $V'$. If $U$ met $V$, then $V\subseteq U\cap I$, contradicting
$V\cap R\neq\emptyset$. Hence $U\cap V=\emptyset$. Then $U\cap I\subseteq V'$, and since $V'$ meets $U$,
also $V'\subseteq U\cap I$. Symmetrically $U'=V\cap I$. Putting $I_1=U\cap I$ and $I_2=V\cap I$ gives
(iii). Conversely in (i) the block $L$ avoids all of $O_2$ and $I$ lies in one
block and misses the other. Interchanging the supports gives (ii). In (iii)
the two large blocks are disjoint and each small block lies wholly in the opposite
large block, proving compatibility.
\end{proof}
A nonempty support at budget two takes either one block or a split into two blocks. The remaining values
are described by the following remark, so that the constraint between any two nonempty supports is known
exactly.
\begin{remark}[one-block values and nested characters]\label{rem:domain}
For crossing supports the unsplit $O_1$ is compatible precisely with
$\{I,R\}$ on $O_2$. A block meeting $I$ must lie in $O_1$, since it cannot
contain $L$. Thus it misses $R$, forcing the other block to contain all of $R$
and none of $I$. The other direction is immediate. Interchanging the roles
gives the corresponding statement for unsplit $O_2$.

For $O_1\subseteq O_2$, an unsplit $O_2$ permits every value on $O_1$.
Against a split $\{A_2,B_2\}$, if $O_1$ lies inside one block, every value on
$O_1$ works. Otherwise $O_1$ meets both blocks. A block of $O_1$ meeting both
would have to contain both and hence all of $O_2$. This is possible only for
the unsplit value with $O_1=O_2$. The only compatible proper split is therefore
$\{O_1\cap A_2,O_1\cap B_2\}$. Disjoint supports impose no mutual restriction.
\end{remark}

The number of compatible
pairs of proper splits is
\[
 (2^{|R|}-1)+(2^{|L|}-1)-1+(2^{|I|}-2).
\]
Choose the nonempty private block in (i) or (ii). Choosing $R_2=R$
in (i) and $L_2=L$ in (ii) gives the same pair of splits, so subtract
one. Case (iii) contributes one choice for each nonempty proper $I_1$.
There are two additional pairs with
one unsplit support. To count all candidate pairs, fix one anchor in each
support. A value on $O$ is uniquely represented by the block missing its
anchor, using the empty block for the unsplit value. This gives
$2^{|O_1|-1}2^{|O_2|-1}$ candidate pairs before testing compatibility,
of which $2^{|L|}+2^{|R|}+2^{|I|}-3$ are accepted.

\section{Uniform reductions and complexity}\label{sec:uniform}
Sections~\ref{sec:missing} and~\ref{sec:complete} already prove the
classical hardness results from 3-SAT. What would it take to check
the argument starting with the computation of a machine? We must
explain how an accepting run becomes a formula and how a single
program writes the reduction in polynomial time for all input sizes.
The diagram shows the route. The reverse arrows give independent
checks of membership.
\[
\underbrace{\text{Binary words}}_{\texttt{WordNP}}
\xrightarrow{\quad\S\,6.4\quad}
\underbrace{\text{Gate equations}}_{\texttt{GateNP}}
\xleftrightarrow{\quad\S\,6.3\quad}
\text{3-SAT}
\xleftrightarrow[\S\,6.2]{\quad\S\S\,4,5\quad}
k\text{-SH}
\]
Read from left to right for hardness. We explain the constructions
from the matrix end first. Section~6.5 identifies the step from the
verified table costs to ordinary bit complexity.

\subsection{Dimensions, programs and work}
The two input dimensions are explicit. For a matrix they count rows and columns.
For a three-literal formula they count variables and clauses. An index type
(\lean{Sorts}) is built from the two ranges, fixed finite sets, the range of
$3q+2$ copy positions when the second dimension is $q$, products, disjoint sums
and an optional extra element. There is also a clock range of size
$(n+2)^{r+1}+1$ for first dimension $n$ and fixed natural number $r$.
For fixed $k$, subsets of a fixed pool can thus
index columns. Every index count is a polynomial with natural coefficients.

A program (\lean{Prog}) is one finite expression for all dimensions.
Its basic instructions build tuples and tagged values, compare indices,
branch, read and fill tables, and take conjunctions over a range. They
also allow fixed finite maps, the constants zero and one, and tests for
presence, nonzero values and equality of entries.

Two more operations locate literal $i$ of clause $c$ at position $3c+i$
and advance a copy index cyclically. For the machine simulation we can
compare clock positions and convert them to input indices, returning a
missing index beyond the end of the input.
The output sizes are determined by the index types before the data are read.

The work relation \lean{Runs} charges unit cost for individual index, reference
and table operations. Combining expressions of costs $p,q$ costs $p+q+1$,
including both arms of a case distinction. Tabulation of a body of cost $p$
over $s$ indices costs $1+s(p+1)$ including writes. A conjunction over $s$
entries costs $1+s$. Structural induction therefore supplies a polynomial work
certificate for every such program (\lean{program\_cost}). The cost concerns
the specified operations and includes constructing intermediate tables.
For dimensions $a,b$, a single exponent $e$ bounds the work by $(a+b+2)^e$
at all sizes (\lean{degree\_bound}). Indeed exponents add under products,
and their sum plus one suffices for addition.

\paragraph{Verification cost.}
The mask test in Lemma~\ref{lem:np} is a program on the matrix and its guessed
bits (\lean{table\_membership}). There is also a direct formula count. Count each
occurrence of a matrix test or mask bit as one gate, each Boolean connective as
one, and each finite conjunction or disjunction as one gate with all its inputs
expanded. The observation test at one column and two rows takes $9+k$ gates.
Testing a pair of masks for disjointness or either inclusion takes $5+10n$.
Write $H(s,t)=1+st$ for one conjunction or disjunction of $s$ formulas
of size $t$. For positive $m,n,k$ the size is $O(m^2n^3k^2)$.
The exact count in \lean{verificationFormula\_size} is
\[
\begin{aligned}
  1 &+ H(m,H(n,H(n,9+k)))\\
    &+ H(m,H(n,H(k,H(m,H(n,H(k,5+10n)))))).
\end{aligned}
\]
This counts repeated tests separately. It is a different measure from the
program work relation.

\subsection{From a matrix back to three-literal clauses}
Start with the same mask bits. For a request $(c,x,y)$ say it is active if the
anchor $x$ has a positive observed state and $y$ is observed. A positive demand
is an active request with equal states. A negative demand is an active request
with unequal states. Write $w_i$ for the bit at $y$ of mask $i$ at $(c,x)$.

Give each request prefix bits $p_0,\ldots,p_k$. Fix $p_0$ false and $p_k$
to the positive demand bit. For each $0\le i<k$ impose
\[
             \neg p_{i+1}\lor p_i\lor w_i.
\]
If $p_k$ is true then at least one $w_i$ is true, by following the implications
back to $p_0$. Conversely for a positive demand choose the prefix disjunctions
of the $w_i$. For other requests set the prefix bits false. In addition impose
$\neg w_i$ for every negative demand, using a tautology otherwise. This works
even for $k=0$, when the two endpoint constraints are on the same bit.

For each ordered pair of masks give three selector bits $d,l,r$ and impose
$d\lor l\lor r$. With membership bits $u,v$ at a row, require
\[
 (\neg d\lor\neg u\lor\neg v),\qquad
 (\neg l\lor\neg u\lor v),\qquad
 (\neg r\lor u\lor\neg v).
\]
These enforce disjointness, forward inclusion or reverse inclusion throughout
the masks. At least one selector must be true, and any valid relation can
be selected. Repeating literals fills short clauses. With $a=mn^2$ requests
and $b=(mnk)^2$ ordered mask pairs, the displayed construction uses
$ak$ mask bits, $a(k+1)$ prefix bits and $3b$ selector bits. In total
there are $a(2k+1)+3b$ variables and $a(2+2k)+b(1+3n)$ clauses, including tautologies.
Lean proves the equivalence and uniform construction for arbitrary matrices
(\lean{reverse\_iff}, \lean{to\_sat}). Counting the index types gives the two sizes
(\lean{reverse\_dimensions}).

\subsection{Boolean gate verifiers}
In \lean{GateNP}, a uniform program writes a table of equations $C=A\land B$
on signed Boolean wires. A guess assigns one truth value to each wire. Acceptance
means that every equation holds. Both the row and wire indices are polynomial
sorts. Cycles and repeated wires are allowed. For each row write the clauses
\[
 (\neg A\lor\neg B\lor C),\qquad (A\lor A\lor\neg C),\qquad
 (B\lor B\lor\neg C).
\]
In reverse, for a clause $A\lor B\lor C$ use private wires
$u=\neg A\land\neg B$, $v=u\land\neg C$, and $v=v\land\neg v$.
Thus $v=\neg(A\lor B\lor C)$, and the last equation forces $v$ false.
These translations preserve satisfiability
and use uniform programs. Applying the reverse reduction from matrices first
proves \lean{gate\_membership}.

\paragraph{Composition.}
The predicate \lean{ReducesToStar} specifies two stages. First write a three-literal
table. Then number its variables and clauses and apply the appropriate reduction
from Sections~\ref{sec:missing} and~\ref{sec:complete}. All bijections to initial
integer ranges preserve satisfiability. If the first program costs $p$ on input
dimensions $d$, writes a table with $v$ variables and $q$ clauses, and the
second program has cost $h$, the composed schedule is
\[
                p(d)+v+3q+h(v,q).
\]
The middle terms charge the renumbering pass. Every index sort admits a
uniform numbering by mixed radix on products, offsets on sums and a reserved
code for absence (\lean{sort\_numbering}). A fixed sort needs a bounded
number of index operations per conversion. The result is polynomial by
substitution. A fixed reduction thus works for every \lean{GateNP} verifier
after its own first stage, without assuming hardness of a source language.

\paragraph{What Lean verifies.}
For each fixed $k\ge2$, \lean{missing\_complete} proves membership of the general
matrix problem in \lean{GateNP}, the direct reduction from arbitrary three-literal
tables, and the reduction from every \lean{GateNP} language. All reduction outputs
are binary with weight $k+1$ and may contain missing entries. For $k\ge3$,
\lean{complete\_data} gives the same conclusions with complete outputs.
In the three clauses of \lean{StarComplete}, the completeness flag restricts the
reduction outputs. Gate membership is for the general language of arbitrary
matrices. In \lean{TableNP}, a uniform \lean{Prog} verifier reads an input
matrix and a polynomial-size table of guessed bits. It accepts the matrix
if some choice of those bits passes the test. Lean verifies such a test for
the restricted languages (\lean{restricted\_membership}). It checks the alphabet and missingness

condition and tests that each column has at least $k+1$ but fewer than $k+2$
distinct positive rows, with fixed $k$, before applying the certificate test.
The same threshold test can count zeros (\lean{zero\_membership}).
To test for at least $i+1$ qualifying rows, find one such row and test for at
least $i$ among the remaining rows. The recursion unrolls at fixed depth.
The missing-data reduction has two zeros per column at budget two and $k+2$
at larger budgets. Its equivalence is verified for labelled vertex trees as
well as clade systems.

\subsection{How a bounded machine run gives gate equations}
Consider a fixed nondeterministic one-tape machine. Its finite transition table
takes a state, a scanned symbol and a branch choice. The entry is either undefined
or specifies a new state, a symbol to write, and a motion left, right or stationary.
The input is a padded tape on a nonempty finite line $A$. Use the same line for
time. Initially the head is at the left end in the start state. It cannot leave
the line and it must be in an accepting state at the final time.

Imagine the tape at each time as a row in a table. To check one step,
look at the head position $x$ to learn the transition, then compare
an arbitrary position $y$ before and after it. Varying $y$ checks the
entire new row. The remaining difficulty is to ensure that all these
checks use the same head.

A tableau cell stores a symbol, a state, a branch, a prefix bit and a head bit.
Only the head cell supplies the state and branch at a given time. For all time
pairs $t,u$ and position pairs $x,y$, inspect
\[
                (t,x),\qquad (t,y),\qquad (u,y).
\]
Require the prefix bit at the right end to be true. A true bit at the left end
or a rise from false to true across adjacent cells requires a head at the true
cell. Pair tests forbid two distinct heads. Hence the first true prefix bit
locates the unique head. Check the initial tape, initial head and state, and the
final acceptance condition. For consecutive times, when $x$ is the old head,
require a defined transition. At $y=x$ check the written symbol, and elsewhere
check that the symbol persists. When $y$ is the next head, check the new state
and prescribed motion. Reusing the same branch at $(t,x)$ ensures the same
transition in every check of that step.

An accepting run fills the tableau by setting the prefix bits from the head
rightwards. Conversely, read the head and its state and branch in each time
slice. The checks just given supply every transition and all tape updates,
including at the boundaries. This is the equivalence \lean{tape\_iff}.

\paragraph{Fixed-width constraints.}
Give each cell one bit per possible record. To encode a record, set just its bit.
Use a fixed total decoder, choosing a default record for malformed encodings.
The same cell always decodes the same way, and every desired record can be
encoded. Thus the three cells in a window require a fixed number of bits.
For a local rule
on a fixed index set $K$, introduce, for every bit pattern $b$ and subset
$S\subseteq K$, a wire asserting agreement with $b$ on $S$. Set the empty
agreement true. The agreement on $S\cup\{i\}$ is the conjunction of agreement
on $S$ with the signed test for bit $i$. Forbid full agreement with each
disallowed pattern. Constant requirements use equations $w=w\land\neg w$
for false and $\neg w=\neg w\land w$ for true. Induction on $S$ proves exactness.
The number of wires and equations per rule depends only on the fixed width.
This is the local compilation in \lean{local\_gate\_np}.

On a polynomial index sort with a uniform comparison program, the first and
last elements and adjacency can be tested by quantifying over the sort.
There are $|A|^4$ windows, each with fixed-width cell tests and access to the
input symbol and order facts. The reduction thus uses a common finite program
for all sizes of the padded tape (\lean{tm\_gate\_np}).

\paragraph{Starting from words.}
For a binary word of length $n$, fix a natural exponent parameter $r$ and put
$T=(n+2)^{r+1}$. Use positions and times $0,\ldots,T$. A fixed map sends each
bit and the blank to tape symbols. A program tabulates the initial tape, reading
the word at each position below $n$ and supplying blanks elsewhere.
The machine has a nonempty set of branch choices. It takes exactly $T$ steps
and may use stationary accepting loops to fill spare time.

The predicate \lean{WordNP} requires a single such machine, encoding and
parameter $r$ recognizing the language at every length. Composing the initial
tape program with the preceding construction gives \lean{word\_verifier}.
Consequently \lean{machine\_classification} reduces every such language to
each of the two restricted matrix problems in its hard range, starting from
the word itself. It also proves membership of the restricted problems in
\lean{TableNP}. The word length supplies the first input dimension and the
second can be set to zero.

\subsection{From the cost model to ordinary complexity}
For the concrete problems here, use dense tables, list the index ranges or
include their dimensions in unary, and write cell states in binary with a tag
for missing data. Indices of polynomial ranges require logarithmically many bits
in the dimension sum plus two. Products and tagged sums have fixed depth.
Enumerate their elements in lexicographic or summand order. Fixed finite maps
have constant truth tables. Each test on two states costs at most a scan of
their encodings. Even replacing a random access by a full scan of a polynomial
table costs only polynomial time. The constructions store polynomially many
entries, each a tuple of indices, a tag, an input value or a bit. The schedules
for the recursive and deletion algorithms likewise allow polynomial overhead
for maintaining finite sets. These observations give conventional polynomial
algorithms and reductions under explicit encodings.

The simulation argument concerns these concrete representations. The Lean
statements distinguish \lean{GateNP}, a class defined by uniform gate equations,
from the standard bit-string definition of NP. In ordinary complexity terms,
take a one-sided machine whose branches all halt by a polynomial bound
$p(n)$. Choose $r$ so that $(n+2)^{r+1}\ge p(n)$ for every $n$. For example,
bound each monomial by its absolute coefficient times $(n+2)^{\deg p}$
and absorb the sum of coefficients by a further power of $n+2$.
Starting at position zero, the head cannot pass position $T$ in $T$ steps.
Add stationary loops at accepting halts and leave rejecting halts without
transitions. This preserves acceptance and gives the clock convention above.
The ordinary hardness arguments already follow independently from the explicit
3-SAT constructions. They need no assertion
that arbitrary Lean types or arbitrary functions have efficient encodings.

\section{Computational checks}
Small computational searches helped us discover both gadgets.
For the quartet gadget we compared the columns satisfied by small trees,
keeping constraints that excluded unwanted trees. For the variable gadget
we searched over matchings with two auxiliary vertices. Neither proof
depends on the search.

\paragraph{Small independent checks.} We enumerated all 105 rooted binary trees on
$a,b,c,d,w$. Of the 35 displaying $ab|cd$, exactly 15 satisfy the two columns, and
no other tree does. This distinction matters. Completeness permits choosing where
to put $w$. It does not require every placement to work. On seven leaves we also
checked all 10,395 rooted binary trees for the four-filler example with no old zeros.
All 2,835 trees satisfying the four enlarged columns gave the required two-clade cover
avoiding the pool. The executable triple procedure accepted the empty
family and all four triples on four leaves with extra supports of sizes zero, one
and two. It rejected the six triples through a fixed leaf among five
(Appendix~\ref{app:examples}).

\section{Concluding remarks}
The first weight that can constrain a tree is $k+1$. With missing entries,
two columns can isolate a quartet at this weight. With complete data,
the same weight forces a pair of carriers to share a branch. On triples,
two disjoint pairs cannot compete for credit on the same support.
That simple fact gives the matching algorithm. The local algorithm
explains a different aspect of the same boundary. Compatible choices
on triples can be combined by a majority vote.

For complete data at budget two, a larger support may require a choice
between many splits. Lemma~\ref{lem:overlap} describes exactly how two
such choices interact. Coordinating those choices across an entire family
is a separate question. For complete binary data at budget two with unrestricted column weights, see the companion paper \href{https://github.com/lixiviant-ai/palomar-complete-two-star/tree/a73af0eff2417b52a2cea375e0af256bc1469f64}{\emph{Complete-Data Two-Star Homoplasy in Polynomial Time}}.

\clearpage
\appendix
\section{Transferring arbitrary binary instances to larger budgets}\label{app:lock}
A binary instance at budget two can be converted to an equivalent instance
at any fixed $k>2$, regardless of column weight. The construction preserves
completeness and adds only $(k-2)\binom{2k-1}{k-1}$ columns in total.
The idea is to force $k-2$ prescribed pairs to be cherries (two-leaf
clades), then spend one origin per pair in each old column.

\begin{lemma}[pigeonhole cherry lock]\label{lem:lock}
For $k\ge 1$, let $F$ contain distinct leaves $p,g$ and a set $U$ of $2k-1$ distinct fillers disjoint from the pair. For every
$S\subseteq U$ with $|S|=k-1$ add the character with $1$ on $\{p,g\}\cup S$, $0$ on
$F\setminus(\{p,g\}\cup S)$ and $?$ elsewhere. In every binary tree in which these characters have
budget $k$, $\{p,g\}$ is a cherry of $T|F$. Conversely, if $\{p,g\}$ is a cherry of $T|F$ then
every lock character has budget $k$.
\end{lemma}
\begin{figure}[!ht]\centering
\begin{tikzpicture}[x=0.9cm,y=0.7cm,leaf/.style={circle,draw,inner sep=1.2pt,font=\small},
  int/.style={circle,fill=black,inner sep=1pt}]
\node[leaf,fill=green!20] (p) at (0,0) {$p$}; \node[leaf,fill=gray!25] (g) at (1,0) {$g$};
\node[int] (pg) at (0.5,1) {}; \draw (pg)--(p) (pg)--(g);
\foreach \i in {1,...,5} {\node[leaf,fill=yellow!20] (u\i) at (2.2+\i,0) {$u_{\i}$};}
\node[int] (s1) at (3.7,1) {}; \draw (s1)--(u1) (s1)--(u2);
\node[int] (s2) at (5.7,1) {}; \draw (s2)--(u3) (s2)--(u4);
\node[int] (t) at (4.4,2.2) {}; \draw (t)--(s1) (t)--(s2) (t)--(u5);
\node[int] (r) at (2.4,3.2) {}; \draw (r)--(pg) (r)--(t);
\begin{scope}[on background layer]
\node[draw=green!50!black,fill=green!8,rounded corners,inner sep=3pt,fit=(p)(g)] {};
\end{scope}
\node[font=\small,align=left,anchor=west] at (8.6,1.6) {For $k=3$ take all pairs $S$ of fillers.\\
Put ones on $\{p,g\}\cup S$ and zeros elsewhere on $F$.\\[2pt]
The cherry $\{p,g\}$ and two singletons cover\\
each such column.};
\end{tikzpicture}
\caption{The pigeonhole cherry lock (Lemma~\ref{lem:lock}) with $k=3$ and $2k-1=5$ fillers. Once
$\{p,g\}$ is a cherry, a pad $p$ with value $1$ next to its guard $g$ with value $0$ costs exactly
one clade.}\label{fig:lock}
\begin{proof}
For $k=1$ the unique column forces the pair directly. For $k\ge2$, by Lemma~\ref{lem:local}(ii) work in the binary tree $T|F$, in which the lock characters are
complete. A lock character has $k+1$ ones and is covered by $k$ clades free of its zeros, so one of
these clades contains two of its ones. That clade contains only ones, and every clade with at least
two leaves contains a cherry. The cherries of a binary tree are pairwise disjoint pairs. Suppose
$\{p,g\}$ is not a cherry. Remove from $U$ the at most two fillers that form a cherry with $p$ or
with $g$. At least $2k-3$ fillers remain, and the cherries among them form a matching. Picking one
filler from each matched pair and all unmatched fillers gives at least $k-1$ fillers. Choose $k-1$ of them as $S$, containing no
cherry. Then $\{p,g\}\cup S$ contains no cherry, a contradiction. The converse uses the cherry
$\{p,g\}$ and the $k-1$ singletons of $S$.
\end{proof}

\begin{lemma}[padding]\label{lem:pad}
Let $P$ be a set of pads disjoint from both $O$ and $N$, with distinct guards $g(p)$ outside $P\cup O\cup N$, and let $F$ contain $O\cup N\cup P\cup g(P)$. If
$\{p,g(p)\}$ is a cluster of $T|F$ for every $p\in P$, then
$\comp_T(O\cup P,\,N\cup g(P))\le |P|+j$ implies $\comp_T(O,N)\le j$. Conversely, singletons of the
pads extend a cover of $O$ by $j$ clades avoiding $N\cup g(P)$ to a cover of $O\cup P$ by $|P|+j$
clades.
\end{lemma}
\begin{proof}
A clade of the cover containing $p$ meets the lock clade $B$ with $B\cap F=\{p,g(p)\}$. It cannot
contain $B$, which holds the zero $g(p)$, so it lies inside $B$ and meets $F$ only in $p$. These
$|P|$ clades are distinct, contain no leaf of $O$, and the remaining at most $j$ clades of the cover
cover $O$ while avoiding $N$.
\end{proof}

\end{figure}

\paragraph{General transfer.} For an arbitrary binary budget-two instance, use $k-2$
new pad--guard pairs and a common set of $2k-1$ fillers for $k>2$.
Lock every pair with $F$ the entire enlarged leaf set. Add each pad to every old
positive set and each guard to every old negative set, leaving fillers missing in
these columns. Refine any solution to binary form, apply the locks and then
Lemma~\ref{lem:pad}. In reverse make a new root with the original tree, the
cherries and the individual fillers below it. Suppress the old root if unary.
Every old clade is retained and avoids the new zeros. At $k=2$ use the identity map. This proves the general transfer even for unbounded weights.
For complete columns, set the fillers to zero as well. It costs
$(k-2)\binom{2k-1}{k-1}$ additional columns in total at fixed $k$.
\section{Formal correspondence}\label{app:formal}
The comparison statements are in \texttt{Homoplasy.Results}.
The clade label is the label at the lower endpoint of an edge. Origins are maximal
clades with that positive label. The all-zero root is implicit. A binary clade system
in Lean resolves every nonsingleton member internally. Resolution at the root can
be completed separately. The empty clade contributes nothing to any cover.

\begin{center}\footnotesize
\begin{tabular}{@{}p{.34\linewidth}>{\raggedright\arraybackslash}p{.60\linewidth}@{}}
\toprule
Mathematical assertion & Compared declarations\\\midrule
Labels and indicators & \lean{r01\_lemma1}, \lean{r02\_expansion}, \lean{r03\_budget\_one}\\
Refinement and display & \lean{r04\_binarize}, \lean{r05\_quartet\_reduction}\\
Pool and column count & \lean{pool\_iff}, \lean{quartet\_lift\_length}\\
Missing-data reduction & \lean{quartet\_lift\_shape}, \lean{quartet\_lift\_iff}\\
Cherries and matching & \lean{r18\_cherry\_general}, \lean{matching\_iff\_complete}\\
Clause construction & \lean{sat\_matching\_iff}, \lean{sat\_sizes}\\
Complete reduction & \lean{uniform\_matching\_reduction}, \lean{complete\_labels}, \lean{sat\_complete}\\
Triples & \lean{score}, \lean{triples}\\
Crossing and nesting & \lean{r23\_overlap\_trichotomy}, \lean{r26\_one\_block\_overlap}, \lean{r27\_nested\_split}\\
Lock & \lean{r06\_lock}, \lean{r09\_lock\_complete}\\
Padding & \lean{r07\_padding}, \lean{r08\_pad\_complete}\\
Trees and clade count & \lean{tree\_iff\_clades}, \lean{hierarchy\_bound}, \lean{covers\_iff\_maxPure}\\
Budget one & \lean{build\_one\_correct}, \lean{build\_one\_work}\\
Small supports & \lean{triple\_correct}, \lean{triple\_cost}\\
Crossing and guards & \lean{exact\_overlap}, \lean{assembly\_vertex\_iff}\\
Program costs & \lean{sort\_cost}, \lean{program\_cost}\\
Membership and clauses & \lean{table\_membership}, \lean{to\_sat}\\
Completeness & \lean{missing\_complete}, \lean{complete\_data}\\
Machines & \lean{word\_verifier}, \lean{machine\_classification}\\
Polynomial degree & \lean{degree\_bound}\\
Local test limitation & \lean{no\_universal\_tree}, \lean{pair\_extension}, \lean{pair\_extension\_sharp}\\
\bottomrule
\end{tabular}
\end{center}
The table lists the compared statements. The library also proves the intermediate
claims used in their proofs. In particular \lean{machine\_classification} starts
with a binary word, verifies the computation tableau and produces a reduction
whose outputs have nonempty leaf sets. It proves the equivalence with both clade
labels and vertex trees. The verifier rejects inputs of the wrong shape.
The cost semantics are those of Section~\ref{sec:uniform}. The simulation by
bit tapes and the experimental observations are separate from these formal
statements. Expansion uses all positive natural states, of which only observed
ones need be materialised.

\paragraph{Trees and certificates.}
The formal model \lean{Rooted} orders finite vertices by descent.
Ancestors form chains, the root is the greatest vertex, every vertex has a named
descendant leaf, and a strict descent from a non-root vertex loses a leaf. Lean derives
unique parents, reachability and branching. Distinct non-root vertices have distinct
leaf sets, so counting maximal clades of a positive label counts the changing edges
exactly, even with a stem above all cells. Lean also constructs the vertex tree from
a clade family (\lean{tree\_iff\_clades}), checks the maximal-clade count and locality,
and resolves nonsingleton clades internally. Grouping at the root is conventional.
For the algebraic empty-row case the empty family is feasible. The tree equivalence
uses a nonempty leaf set. Labels in Lean are natural numbers. The labelling
construction of Lemma~\ref{lem:set} uses only observed positive states.

The verifier \lean{checkCertificate} uses $mn^2k$ bits. The budget
truncation is \lean{budget\_cap}. For the recursive algorithm of
Theorem~\ref{thm:k1}, see
\lean{build\_one\_correct} and \lean{build\_one\_work}.

\paragraph{Missing data.}
A choice of reference leaf orients each split away from that leaf
(\lean{quartet\_unrooted}). Deleting an edge separates the descendants
of its child from the rest of the tree, which identifies clade display
with undirected edge separation (\lean{quartet\_edge\_iff}).

For the route from 3-SAT, \lean{satBet\_iff} and \lean{between\_iff}
verify the two transformations of Section~\ref{sec:chain}. The source
is already in three-literal form. The usual conversion from longer
clauses is separate. The composition and its dimensions appear in
\lean{missing\_hard} and \lean{missing\_dimensions}.

The intermediate matrix \lean{missingMap} uses a pool of size $2t+2$
even when $t=0$. At budget two this leaves two extra all-zero rows.
Removing them gives the smaller matrix of Theorem~\ref{thm:k2}
(\lean{two\_hard}). Restriction proves one direction. To recover the
larger tree, attach both leaves directly to the zero root.

\paragraph{Complete data.}
Lean verifies the partition criterion (\lean{complete\_partition\_iff})
and Corollary~\ref{cor:hit} (\lean{matching\_iff\_complete}).
Lean checks the cyclic splitting, matching equivalence,
uniform-weight extension, dimensions and single-bit rule (\lean{split\_projection}).
The proof of \lean{complete\_hard} starts with arbitrary three-position clauses.
The local sharpness example is \lean{triple\_pool\_sharp}.
For triples, Lean checks the scoring identity used with Edmonds'
algorithm. The alternative based on local consistency has its own
executable implementation and correctness proof (\lean{pc\_correct}, \lean{triple\_correct}). The work bound is \lean{triple\_cost}.
Lean proves the full equivalence (\lean{exact\_overlap}) and
the corresponding one-block and nested tests (\lean{exact\_one\_block\_overlap},
\lean{exact\_nested\_split}, \lean{exact\_nested\_one}). The total candidate count is
\lean{all\_pair\_count}. With anchors in $L$ and $R$, the accepted counts with and without unsplit values are
\lean{accepted\_count} and \lean{accepted\_split\_count}.

For Proposition~\ref{prop:limit}, \lean{pair\_extension\_sharp} proves
that the extension bound is tight. The supporting library theorem
\lean{partition\_counterexample} shows that the full partition network
passes path consistency even though no labelled vertex tree exists.

\paragraph{Transfer.}
Lean checks both directions of the lock and padding lemmas,
the entire assembly, preservation of completeness and the number of additional
columns (\lean{assembly\_vertex\_iff}, \lean{assembly\_length}).
In the formal assembly the original budget can be any $j$, the new budget is
$j+|P|$, and any fixed subset of the fillers may be observed as zero on the
padded columns. The guards are distinct and all auxiliary sets are fresh.
The two matrices use the enlarged leaf type throughout. The old columns leave
all new leaves unobserved, which is equivalent to adding or deleting those
leaves by locality.

\paragraph{Authorship and AI use.} The contributor directed the research. GPT-6.3 Astra and Gemini Neon assisted with the arguments, experiments, manuscript and Lean formalization. The statement alignment is self-assessed. Independent human review has not been recorded.

\noindent\href{https://github.com/lixiviant-ai/palomar-star-homoplasy/tree/ffc9141e39ed8c2d46fa5a5bf3c7d37b4dee593e}{Lean 4.35 sources (\texttt{ffc9141e39ed})}.\ifx\PalomarID\empty\else\ Palomar record \PalomarID.\fi

\clearpage
\section{Worked examples verified in Lean}\label{app:examples}
The proof files separate input preparation from correctness. To follow the
hardness proof, start at \lean{machine\_classification} in \texttt{Star/Words.lean}.
The two reductions share the conversion from a computation to signed gate
equations and then to a three-literal formula. The following checks isolate the
parts where changing an encoding could affect the answer. The examples
are checked in \texttt{Star/Examples.lean}.

\paragraph{Repeated variables.}
Consider the clauses $(x,x,x)$ and $(\neg x,\neg x,\neg x)$. They cannot both
be satisfied. For complete data the six positions receive different copies,
including positions carrying the same literal. The cycle makes the copies agree.
For missing data the private points for literal positions remain distinct even
when their signs agree. Both constructions therefore reject this instance.
Deleting either clause gives a positive test.

\paragraph{A missing observation.}
At budget one, take the two columns $(1,1,0)$ and $(0,1,1)$.
The required pairs intersect without containment. Replace the zero at
cell $c$ in the first column by a missing observation, as in the right-hand
matrix of Section~1. Now the first edit can occur above all three leaves
and the second above $b,c$. This tests whether the algorithm distinguishes
a missing observation from a zero.

\paragraph{A matched triple.}
On four leaves every triple contains either the pair $12$ or the pair $34$.
The same two pairs give a tree for every subfamily. On five leaves take
all triples containing leaf $1$. Even if $1$ has a partner, at least
three other leaves remain. Each two of them must form a selected pair,
which is impossible. These examples test both sides of \lean{triple\_correct}.

\end{document}